%% file: paper.tex
\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\pdftrailerid{}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[a4paper,margin=28mm]{geometry}
\usepackage{microtype}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={Two-summand convexification of solid sets in Gaussian and product spaces},pdfauthor={K\"oksal Berkay Denkta\c{s}}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\one}{\mathbf 1}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}

\title{Two-summand convexification of solid sets\\in Gaussian and product spaces}
\author{K\"oksal Berkay Denkta\c{s}\\[2pt]
\small ORCID: \href{https://orcid.org/0009-0008-9261-1007}{0009-0008-9261-1007}}
\date{January 2027}
\begin{document}
\maketitle
\begin{abstract}
If a Borel set \(A\subseteq\R^n\) is closed under decreasing
coordinate magnitudes and has standard Gaussian measure at least
\(1/2\), then \(3(A+A)\) contains a compact solid convex body of
Gaussian measure at least \(1/2\), answering the solid two-sum
question raised in Appendix~A of Hua, Song and Tudose.
More generally, when the coordinates are independent and nonatomic
with log-concave magnitude survival functions, an input of mass
\(\alpha>0\) and a target mass \(0<c<1\) admit the dilation
\[
 \lambda=\max\left\{3,\frac{3(1-\alpha)}{2\alpha(1-c)}\right\}.
\]
The proof adapts the signed thinning kernel of Fang and Wang,
following Li, to split coordinates between the two summands via
complementary masks; pairing opposite masks cancels even Walsh
degrees and leaves only odd degrees to bound by a convex function
in cumulative hazard coordinates. Rescaling the exponents in a
common exponential sublevel then improves the \((1-c)^{-1}\)
factor to the optimal uniform orders: for \(0<\alpha\le1/2\) and
\(1/2\le c<1\), the sharp uniform dilation has order
\(\alpha^{-1}\sqrt{\log(e/(1-c))}\) for Gaussian measure and
\(\alpha^{-1}\log(e/(1-c))\) over the full product class. Both
orders hold for two different solid inputs, and one-dimensional
intervals supply matching lower bounds.
\end{abstract}

\section{Introduction}
A set \(A\subseteq\R^n\) is \emph{solid} if \(x\in A\) and
\(\abs{y_i}\le\abs{x_i}\) for every \(i\) imply \(y\in A\).
This is substantially stronger than invariance under scalar
multiplication by numbers of absolute value at most one. The Minkowski
sum is denoted by \(A+B=\{a+b:a\in A,b\in B\}\), and
\(\gamma_n\) is standard Gaussian probability on \(\R^n\), \(n\ge1\).
The sum of two solid sets is solid: if \(|y_i|\le |a_i+b_i|\),
allocate \(\min\{|y_i|,|a_i|\}\) in the sign of \(y_i\) to the
first piece, and the remainder to the second. Both pieces belong
to their respective solid sets. In particular \(s(A+A)\subseteq
t(A+A)\) whenever \(0\le s\le t\).

Talagrand's convexification question~\cite{Tal95} asks whether large
sets in Gaussian space acquire a large convex subset after a
dimension-independent number of Minkowski additions. The general
problem was settled by Hua, Song and Tudose~\cite{HST26}, building on
Song~\cite{Song26}. Their result represents a random vector dominated
by a standard Gaussian in convex order as a sum of three standard
Gaussian vectors. Neither the general two-sum statement nor exact
representation by two Gaussian vectors is true in general; see
\cite[Section~1]{HST26}.

There is a different two-sum question for solid sets.
Theorem~A.1 of \cite[Appendix~A]{HST26} provides a solid convex body of
Gaussian measure at least \(1/2\) in a universal dilation of
\(A+A+A\), assuming \(A\) is closed, solid, and has sufficiently
large Gaussian measure. After Remark~A.2 they identify the
two-summand version as Talagrand's Problem~3.1 in \cite{Tal95}.
I follow their formulation and convention for solidity
\cite[Appendix~A, footnote~7]{HST26}.

\begin{theorem}[Solid two-sum convexification]\label{thm:gaussian}
Let \(A\subseteq\R^n\) be Borel and solid, with
\(\gamma_n(A)\ge1/2\). There exists a compact solid convex body \(K\)
such that
\[
                 \gamma_n(K)\ge 1/2,\qquad K\subseteq 3(A+A).
\]
\end{theorem}

To split \(x\in\R^n\), assign each coordinate to one of two pieces,
as in \((x_1,0,x_3)+(0,x_2,0)=x\), and look for a large convex
region on which some assignment places both pieces inside \(A\). I
attach to each assignment a signed weight that vanishes whenever its
first piece misses \(A\), so a positive average product between an
assignment and its complement guarantees that at least one split
succeeds. Because reversing the assignment flips the sign of each
odd Walsh degree while preserving the even ones, all even degrees
enter this paired average as nonnegative squares and can be dropped.
Only odd degrees remain to be controlled, which the estimate below
handles separately for degree one and for odd degrees at least three.

Fang and Wang \cite[Theorem~1.2, Lemmas~3.1--3.2]{FW26} use
Li's vanishing kernel method \cite[Section~2]{Li26} to dominate a
thinned random set by a Bernoulli product law. I use thresholds on
continuous magnitudes and bound the odd terms of the paired product
by a convex function. In the Gaussian setting, Mazhar
\cite[Theorems~1.3--1.4]{Mazhar26} gives a constructive
three-sum result and sharp target dependence at fixed large input
mass. Here both masses vary, with two summands and solid inputs.

\subsection{A product-space statement}
Let \(Z=(Z_1,\ldots,Z_n)\) have independent nonatomic real
coordinates with law \(\mu\); sign symmetry is unnecessary since
\(z\in A\) if and only if \(\abs z\in A\) for solid \(A\). Write
\[
 p_i(s)=\PP(\abs{Z_i}\ge s),\qquad
 H_i(s)=-\log p_i(s),\qquad s\ge0,
\]
and assume that each absolute-value survival function \(p_i\) is
log-concave. Equivalently, the cumulative hazard \(H_i\) is convex
and nondecreasing with \(H_i(0)=0\), extended by \(+\infty\) where
\(p_i=0\). Nonatomicity makes \(p_i\) continuous, so the extended
hazard \(H_i\colon[0,\infty)\to[0,\infty]\) is continuous as well.
This increasing-failure-rate condition covers every symmetric
nonatomic log-concave marginal, because the integral of a
log-concave density over a translated ray is log-concave.

\begin{theorem}[All positive input measures]\label{thm:product}
Suppose \(\mu\) is such a product law, \(A\subseteq\R^n\) is Borel and
solid, and \(\alpha=\mu(A)>0\). For any \(c\in(0,1)\) there is a compact
solid convex body \(K\) with
\begin{equation}\label{eq:main}
 \mu(K)\ge c,\qquad K\subseteq \lambda(A+A),\qquad
 \lambda=\max\left\{3,\frac{3(1-\alpha)}{2\alpha(1-c)}\right\}.
\end{equation}
\end{theorem}

Here a convex body means a compact convex set with nonempty
Euclidean interior; no common marginal distribution, normalization,
or density differentiability is assumed, and the hazards may become
infinite at finite support endpoints. When \(\alpha=1\), formula
\eqref{eq:main} reduces to \(\lambda=3\). Theorem~\ref{thm:gaussian}
follows immediately from Theorem~\ref{thm:product} because dilations
of a solid set are nested and the standard Gaussian satisfies the
hazard hypothesis: for its density \(\varphi\) and upper tail
\(Q\), the ratio \(Q(s)/\varphi(s)=\int_0^\infty e^{-sv-v^2/2}\,dv\)
decreases in \(s\ge0\), so the derivative \(\varphi(s)/Q(s)\) of
\(-\log(2Q(s))\) increases.

The rest of the paper is organized as follows. Section~2 sets up
the continuous signed thinning kernel and proves its \(L^2\) energy
bound, and Section~3 carries out the odd-degree hazard certificate
for Theorem~\ref{thm:product} together with its two-input version.
Section~4 rescales a common exponential sublevel to obtain sharp
joint dilation orders in \((\alpha,c)\) for both Gaussian and
general product laws. Section~5 uses the same construction to derive
two-sum quadratic subset constraints of the form in
\cite[Theorem~A.3]{HST26}---membership in \(A+B\) once
\(\sum_{i\in I_k}x_i^2\le |I_k|/L\) across a finite family of
subsets---and Section~6 applies the uncentered kernel bound to
stochastic domination of thinned subgaussian magnitudes.

\section{The continuous signed thinning kernel}\label{sec:kernel}
This section constructs a signed lift \(L_r f\) on coordinate masks
and bounds its \(L^2\) variance by the product-ANOVA energies of
\(f\) weighted by coordinatewise odds. The mask records which
coordinates go to the first piece, and I keep its retention
probability \(t\in(0,1)\) general for the domination theorem in
Section~6. Write \(W=(W_1,\ldots,W_n)\) for a product random vector
on \([0,\infty)^n\) with \(p_i(s)=\PP(W_i\ge s)\); in the
convexification proofs, \(W_i=\abs{Z_i}\). For each finite
\(r_i\ge0\) with \(p_i(r_i)>0\), put
\[
 k_{i,r_i}(w)=\frac{\one_{\{w\ge r_i\}}}{p_i(r_i)}-1,\qquad
 g_i(r_i)=\frac{1-p_i(r_i)}{p_i(r_i)},
\]
so that
\begin{equation}\label{eq:kernelmom}
 \E k_{i,r_i}(W_i)=0,\qquad
 \E k_{i,r_i}(W_i)^2=g_i(r_i).
\end{equation}
Fix \(t\in(0,1)\), let \(M_i\) be independent Bernoulli\((t)\)
variables independent of \(W\), and set
\[
 \phi_t(m)=\frac{m-t}{\sqrt{t(1-t)}},\qquad
 a_t=\sqrt{\frac{t}{1-t}}.
\]
For a deterministic vector \(r=(r_i)_{i=1}^n\) with \(p_i(r_i)>0\),
define the one-coordinate signed kernel and lift by
\begin{align}
 h_{i,r_i}(m,w)&=1+a_t\phi_t(m)k_{i,r_i}(w),                    \label{eq:h}\\
 L_r f(m)&=\E_W\!\left[f(W)\prod_{i=1}^n
                              h_{i,r_i}(m_i,W_i)\right].      \label{eq:lift}
\end{align}
For fixed \(r\), each kernel factor is bounded and integrates to
one in \(w\) by \eqref{eq:kernelmom}. Since \(a_t\phi_t(1)=1\),
evaluating at \(m=1\) gives \(h_{i,r_i}(1,w)=\one_{\{w\ge r_i\}}/p_i(r_i)\),
which vanishes for \(w<r_i\). At \(m=0\) the factor may take
negative values, so \eqref{eq:h} is an algebraic certificate
rather than a probabilistic coupling.

Let \(\nu\) be the product law of \(W\). Any \(f\in L^2(\nu)\) has
an orthogonal product-ANOVA decomposition
\(f=\sum_{I\subseteq[n]} f_I\), defined explicitly by
\[
 f_I=\sum_{J\subseteq I}(-1)^{|I\setminus J|}
                        \E[f(W)\mid W_J],
 \qquad f_\varnothing=\E f(W).
\]
By independence and inclusion--exclusion, \(f_I\) depends only on
the coordinates in \(I\) and has conditional mean zero in every
\(i\in I\) with the remaining coordinates fixed, almost everywhere.
Distinct components are therefore orthogonal, and summing over
\(I\subseteq[n]\) cancels every conditional expectation except the
full one on \([n]\), yielding
\begin{equation}\label{eq:anova}
 \norm{f}_{L^2(\nu)}^2=\sum_{I\subseteq[n]}
                          \norm{f_I}_{L^2(\nu)}^2.
\end{equation}

\begin{lemma}[Kernel energy bound]\label{lem:kernel}
For every \(f\in L^2(\nu)\) and deterministic \(r\) as above,
\[
 \E_M\abs{L_r f(M)-\E_W f(W)}^2
 \le \sum_{\substack{I\subseteq[n]\\I\ne\varnothing}}
       \left(\frac{t}{1-t}\right)^{|I|}
       \norm{f_I}_{L^2(\nu)}^2 \prod_{i\in I} g_i(r_i).
\]
If the constant \(\E_W f(W)\) is not subtracted, the corresponding
bound includes the term indexed by \(\varnothing\).
\end{lemma}
\begin{proof}
Expand the finite product in \eqref{eq:lift}:
\[
 L_r f(m)=\sum_{I\subseteq[n]}a_t^{|I|}
    \left(\E_W f(W)\prod_{i\in I}k_{i,r_i}(W_i)\right)
                              \prod_{i\in I}\phi_t(m_i).
\]
The products in the last factor form the orthonormal Walsh basis for
the mask measure. Parseval's identity identifies the energy with the sum of
the squared coefficients, with the constant omitted for the centered
energy. The coefficient for \(I\) is unchanged if \(f\) is replaced
by \(f_I\): for \(J\ne I\) the integrand for \(f_J\) integrates to
zero in a coordinate of \(I\setminus J\) by
\eqref{eq:kernelmom}, or in a coordinate of \(J\setminus I\) by
the ANOVA conditional mean-zero property. Cauchy--Schwarz and
independence in \eqref{eq:kernelmom} now give
\[
 \left|\E_W f_I(W_I)\prod_{i\in I}k_{i,r_i}(W_i)\right|^2
 \le \norm{f_I}_{L^2(\nu)}^2\prod_{i\in I}g_i(r_i).
\]
Substitution yields the asserted bound.
\end{proof}

The parity argument below has a discrete precedent. In
\cite[Lemma~2.5]{Li26}, Li bounds the negative eigenvalues on
odd levels of a Boolean kernel. Here the signs come from pairing
two Fang--Wang lifts at complementary masks. The size of each
coefficient depends on a vector of continuous thresholds.

\section{A direct convex hazard certificate}\label{sec:direct}
Return to the product law \(\mu\) of Section~1.1 and let
\(W=\abs Z\) coordinatewise, with product magnitude law \(\nu\).
Take \(t=1/2\),
\[
 f=\one_{A^+},\quad A^+=A\cap[0,\infty)^n,\quad
 \alpha=\E_W f(W),\quad b_I=\norm{f_I}_{L^2(\nu)}^2
                  \quad(I\ne\varnothing).
\]
Solidity gives \(f(\abs Z)=\one_A(Z)\), so this \(\alpha\) is
the original input mass. Since \(f\) is an indicator, \eqref{eq:anova} implies
\begin{equation}\label{eq:varmass}
              \sum_{I\ne\varnothing} b_I=\alpha(1-\alpha).
\end{equation}
The set \(A^+\) is downward in the coordinatewise order. If
\(m\odot r\notin A^+\), every \(w\) with nonzero product kernel in
\eqref{eq:lift} satisfies \(w\ge m\odot r\), and therefore also
\(w\notin A^+\). Here \(\odot\) denotes coordinatewise
multiplication. Hence \(L_r f(m)=0\) on this failure event.

Write \(d_I=\E[f(W)\prod_{i\in I}k_{i,r_i}(W_i)]\).
At \(t=1/2\), the Walsh functions are products of the signs
\(2m_i-1\), so orthogonality gives
\begin{align}
 \E_M[L_r f(M)L_r f(1-M)]
 &=\sum_I(-1)^{|I|}d_I^2 \notag\\
 &\ge\alpha^2-\sum_{|I|\ {\rm odd}} b_I\prod_{i\in I}g_i(r_i).
 \label{eq:pair}
\end{align}
Indeed \(d_\varnothing=\alpha\), each other even term is
nonnegative, and the proof of Lemma~\ref{lem:kernel} bounds each
\(d_I^2\) separately. A positive average implies that for some mask
neither lift vanishes. Thus \(m\odot r\) and \((1-m)\odot r\)
both belong to \(A^+\), even though the lifts may have either sign.

\subsection{A convex bound for the odd degrees}
Set \(0<\kappa\le1/3\), \(\rho=3\kappa\le1\), and
\(u_i=H_i(|x_i|)\), assuming for now that every \(u_i\) is finite.
Because the variables \(U_i=H_i(|Z_i|)\) are independent standard
exponentials (continuity of each magnitude distribution makes its
distribution function evaluated at \(|Z_i|\) uniform even if the
support has gaps, and \(p_i\) is one minus that function),
\(\E e^{sU_i}=1/(1-s)\) for every \(s<1\). To bound the mean of the
odd-degree sum in \eqref{eq:pair} by \((\rho/2)\sum_{|I|\,\mathrm{odd}}b_I\),
I compare \(g_i(r_i)\) at \(r_i=\kappa|x_i|\) against
\(\rho(e^{u_i/3}-1)\) for singletons---whose expectation is
\(\rho/2\)---and against a multiple of \(e^{u_i/2}\) for odd
degrees \(|I|\ge3\), so that products collapse into a single
exponential of a sum with coordinate mean \(2\).

Convexity of \(H_i\) with \(H_i(0)=0\) gives
\(H_i(\kappa|x_i|)\le\kappa u_i\), and convexity of the exponential
then yields
\[
 g_i(r_i)=e^{H_i(r_i)}-1\le e^{\kappa u_i}-1
         \le\rho(e^{u_i/3}-1)
         \le (7\rho/18)e^{u_i/2}.
\]
Here \(7/18\) is a convenient rational bound above the exact maximum
\(2/(3\sqrt{3})\) of \((e^{u/3}-1)e^{-u/2}\): setting
\(z=e^{u_i/6}\), the last inequality follows from
\(7z^3-18z^2+18=(z-12/7)^2(7z+6)+18/49>0\). Keeping the middle bound
for singletons and the exponential majorant for higher odd degrees,
define on the nonnegative orthant
\begin{equation}\label{eq:psi}
 F(u)=\rho\sum_i b_{\{i\}}(e^{u_i/3}-1)
  +\sum_{\substack{|I|\ge3\\ |I|\ {\rm odd}}}
       b_I(7\rho/18)^{|I|}\exp\left(\tfrac12\sum_{i\in I}u_i\right).
\end{equation}
This function is continuous, convex and coordinatewise nondecreasing.
Hence \(\Psi(x)=F((H_i(|x_i|))_i)\) is convex on the open box
\(D=\prod_i(-R_i,R_i)\), where \(R_i=\sup\{s:p_i(s)>0\}\) may be
infinite. By nonatomicity \(D\) has full measure, and restricting to
\(D\) keeps all survival probabilities strictly positive. Combining
\eqref{eq:pair} with solidity to restore coordinate signs gives
\begin{equation}\label{eq:incl}
 x\in D,\quad \Psi(x)<\alpha^2
 \quad\Longrightarrow\quad
 \kappa x=m\odot(\kappa x)+(1-m)\odot(\kappa x)\in A+A
 \quad\text{for some }m.
\end{equation}

Since \(\E e^{U_i/3}=3/2\) and \(\E e^{U_i/2}=2\), each singleton
term in \(F(U)\) has expectation \(\rho/2\), while each odd degree
\(d\ge3\) contributes \((7\rho/9)^d\le\rho(7/9)^3<\rho/2\) because
\(343/729<1/2\). At degree two the same bound would give
\((7/9)^2>1/2\) at \(\rho=1\), which is why dropping the even
degrees in \eqref{eq:pair} is essential for the factor \(3\).
Summing over odd \(I\) and applying the variance identity
\eqref{eq:varmass} yields
\begin{equation}\label{eq:psiMean}
 \E F(U)\le(\rho/2)\sum_{|I|\ {\rm odd}}b_I
            \le(\rho/2)\alpha(1-\alpha).
\end{equation}

\subsection{Proof of the main theorem}
\begin{proof}[Proof of Theorem~\ref{thm:product}]
Set \(\kappa=1/\lambda\) with \(\lambda\) as in \eqref{eq:main}, so
that \(\E F(U)\le(1-c)\alpha^2\) by \eqref{eq:psiMean}. Markov's
inequality gives \(\PP(F(U)<\alpha^2)\ge c\), and in fact this
probability is strictly larger than \(c\): if all odd coefficients
vanish it equals one, whereas otherwise every \(U_i>0\) almost
surely forces \(F(U)>0\) almost surely, ruling out equality in
Markov's bound on a sublevel of mass at least \(c>0\).

By continuity from below, there is a least integer \(j\ge2\) such
that the compact, convex, downward set
\[
 C=[0,j]^n\cap\{u:F(u)\le(1-1/j)\alpha^2\}
 \quad\text{satisfies}\quad \PP(U\in C)\ge c.
\]
Writing \(h(x)=(H_i(|x_i|))_i\), the pullback
\(K=\{x:h(x)\in C\}\) is solid and convex by downward closure of
\(C\) and coordinatewise convexity of \(h\). Moreover, each
condition \(H_i(|x_i|)\le j\) cuts out a closed bounded interval
inside \((-R_i,R_i)\) because \(p_i\) is continuous and vanishes at
infinity, and \(h\) is continuous on their product; hence \(K\) is
compact, lies inside \(D\), and satisfies \(K\subseteq\lambda(A+A)\)
by \eqref{eq:incl}. Finally, \(\mu(K)\ge c>0\) forces \(K\) to have
nonempty interior: otherwise convexity would confine \(K\) to a
proper affine hyperplane, which has \(\mu\)-measure zero by
conditioning on all coordinates except one with a nonzero normal
coefficient.
\end{proof}

\begin{remark}[Explicitness]
The function \eqref{eq:psi}, the sublevel cutoff and the truncation
index \(j\) determine \(K\) explicitly in terms of integrals, though
evaluating all odd-degree energies may involve exponentially many
terms.
\end{remark}

\begin{corollary}[Two different sets]\label{cor:twosets}
For the same product law, if \(A_1,A_2\) are Borel solid and both
have measure at least \(\alpha>0\), a compact solid convex body of
measure at least \(c\) is contained in
\(\frac{4}{\alpha(1-c)}(A_1+A_2)\).
\end{corollary}
\begin{proof}
Set \(\kappa=\alpha(1-c)/4\), which satisfies \(\kappa\le1/4\), and
write \(a_j=\mu(A_j)\), \(d_{j,I}\), and \(b_{j,I}\) for the two
indicators. When \(A_1\ne A_2\), the paired Walsh expansion contains
cross-products \(d_{1,I}d_{2,I}\) that can be negative at even
degrees as well, so parity cancellation is lost. Normalizing by
\(a_1a_2\) and applying \(2|ab|\le a^2+b^2\) shows that the average
of the first lift times the complementary second lift, divided by
\(a_1a_2\), is at least
\[
 1-\sum_{I\ne\varnothing}
 \tfrac12\left(\frac{b_{1,I}}{a_1^2}+\frac{b_{2,I}}{a_2^2}\right)
 \prod_{i\in I}g_i(r_i).
\]
Since \(\kappa\le1/4\), convexity gives
\(g_i(r_i)\le e^{\kappa u_i}-1\le4\kappa(e^{u_i/4}-1)\le\kappa e^{u_i/2}\),
where the last step uses \((e^{u_i/4}-2)^2\ge0\). Substituting this
majorant into the sum produces a convex increasing function of \(u\)
whose expectation, using \((2\kappa)^{|I|}\le2\kappa\) for
\(|I|\ge1\), is at most
\[
 \kappa\sum_{j=1}^2\frac{1-a_j}{a_j}\le \frac{2\kappa}{\alpha}=\frac{1-c}{2}.
\]
Its strict sublevel at \(1\) therefore has mass greater than \(c\).
Truncating as in the proof of Theorem~\ref{thm:product} and invoking
positivity of the paired average places one piece in \(A_1\) and the
complementary piece in \(A_2\).
\end{proof}

\section{Sharp joint dependence on the two measures}\label{sec:sharp}
The factor \(1/(1-c)\) in the preceding bounds grows quickly near
full target mass; to reduce it to a logarithm, I move \(1/(1-c)\)
into the threshold of a single exponential sublevel and absorb it by
rescaling the exponents. Write \(P=1+\log(1/(1-c))\). Throughout
this section \(A,B\subseteq\R^n\) are Borel solid sets of mass at
least \(\alpha\) under the law in question, including the special
case \(B=A\).

\begin{theorem}[Gaussian sharp order]\label{thm:gaussorder}
Under standard Gaussian measure a compact solid convex body of
mass at least \(c\) lies in \(\lambda(A+B)\) for
\(\lambda=64\sqrt P/\alpha\). When \(0<\alpha\le1/2\) and
\(1/2\le c<1\), any positive dilation working uniformly must be at
least \(\sqrt P/(48\alpha)\).
\end{theorem}

\begin{theorem}[Sharp uniform product order]\label{thm:lcorder}
For all product laws of Theorem~\ref{thm:product}, the same conclusion
holds with \(\lambda=16P/\alpha\). When \(0<\alpha\le1/2\) and
\(1/2\le c<1\), any positive dilation working uniformly over that
class must be at least \(P/(24\alpha)\).
\end{theorem}

Both upper bounds hold for all \(0<\alpha\le1\) and \(0<c<1\), while
both lower bounds already arise in dimension one with \(B=A\).
Although the Gaussian \(S\)-inequality~\cite{LO99} offers an
alternative way to amplify the mass of a symmetric convex body, the
argument below relies only on one-dimensional tails and applies even
when the product law has no log-concave density.

\subsection{A common sublevel for two inputs}
In the notation of Corollary~\ref{cor:twosets}, define normalized
combined weights by \(w_\varnothing=0\) and
\(w_I=(\alpha/2)(b_{1,I}/a_1^2+b_{2,I}/a_2^2)\) for nonempty \(I\),
so that \(\sum_I w_I\le1\). The mixed correlation estimate then
reads
\begin{equation}\label{eq:mixed}
  \sum_I w_I\prod_{i\in I}g_i(|y_i|)<\alpha
  \quad\Longrightarrow\quad y\in A+B
\end{equation}
whenever every coordinate survival \(p_i(|y_i|)\) is positive. On
the full-measure box \(D\) of Section~3, write \(u_i=H_i(|x_i|)\)
and set
\[
 z_I=\tfrac12\sum_{i\in I}u_i-|I|\log 2,\qquad
 S(x)=\sum_I w_I e^{z_I}.
\]
Each exponential has mean one, so \(\E S\le1\). By the strict Markov
argument of Section~3.2 (either \(S\) vanishes identically or it is
positive everywhere), the strict sublevel \(S(x)<1/(1-c)\) has mass
greater than \(c\), and its compact truncation gives a solid convex
body of mass at least \(c\).

I claim that to ensure \(x/\lambda\in A+B\) on this sublevel it
suffices that, throughout \(D\),
\begin{equation}\label{eq:scale}
  g_i(|x_i|/\lambda)\le(\alpha/16)\exp(u_i/(2P)).
\end{equation}
Indeed, multiplying \eqref{eq:scale} over any nonempty \(I\) gives
\[
 \prod_{i\in I}g_i(|x_i|/\lambda)
 \le \left(\alpha 2^{1/P}/16\right)^{|I|} e^{z_I/P}
 \le (\alpha/8)e^{z_I/P}.
\]
Moreover, for every real \(z\),
\[
 e^{z/P}\le 3+(1-c)e^z.
\]
For \(z\le P\) one has \(e^{z/P}\le e<3\), while for \(z\ge P\) the
inequality \(z/P\le z+1-P\) (since \(P\ge1\)) together with
\(e^{1-P}=1-c\) gives \(e^{z/P}\le(1-c)e^z\). On the sublevel
\(S(x)<1/(1-c)\), the left side of \eqref{eq:mixed} at
\(y=x/\lambda\) is therefore at most
\((\alpha/8)(3+(1-c)S(x))<\alpha/2<\alpha\).

\subsection{The two scales}
For \(0\le a\le1/4\), convexity of \(H_i\) and the exponential
gives
\[
 g_i(as)\le e^{aH_i(s)}-1\le 4a(e^{H_i(s)/4}-1)\le a e^{H_i(s)/2},
\]
where the last step uses \((e^{H_i(s)/4}-2)^2\ge0\). Taking
\(s=|x_i|/P\) and \(a=\alpha/16\), and noting that
\(H_i(s)\le u_i/P\) by convexity, verifies \eqref{eq:scale} for
\(\lambda=16P/\alpha\) and proves the product upper bound.

For the standard normal density \(\varphi\), write
\(Q(s)=\int_s^\infty\varphi(v)\,dv\) and \(H(s)=-\log(2Q(s))\).
For every \(s\ge0\),
\begin{equation}\label{eq:normal}
 s^2/2\le H(s)\le s^2+\log 2,
\end{equation}
obtained by integrating
\(e^{-s^2}\varphi(2v)\le\varphi(s+v)\le e^{-s^2/2}\varphi(v)\) over
\(v\ge0\) (using \((s+v)^2\le2s^2+4v^2\) and
\(\int_0^\infty\varphi(2v)\,dv=1/4\)). Taking
\(s=|x_i|/(2\sqrt P)\) gives \(s^2\le u_i/P\) and hence
\(e^{H(s)/2}\le 2e^{u_i/(2P)}\), so choosing \(a=\alpha/32\)
verifies \eqref{eq:scale} at the Gaussian scale
\(\lambda=64\sqrt P/\alpha\).

\subsection{Matching examples}
In dimension one, take \(A=B=(-4\alpha,4\alpha)\). The Gaussian
hazard satisfies \(H'(0)=\sqrt{2/\pi}\ge1/2\) and hence
\(H(s)\ge s/2\) by convexity, whereas the exponential law on the
positive ray has \(H(s)=s\). For either law and \(0<\alpha\le1/2\),
\(H(4\alpha)\ge2\alpha\ge-\log(1-\alpha)\), so the interval has mass
at least \(\alpha\). Since \(\lambda(A+B)=(-8\lambda\alpha,8\lambda\alpha)\)
has measure \(1-e^{-H(r)}\) at radius \(r=8\lambda\alpha\), reaching
mass \(c\) requires \(H(r)\ge-\log(1-c)=P-1\). For the exponential
law this yields \(r\ge P/3\) because \(P-1\ge\log2>1/2\), giving
\(\lambda\ge P/(24\alpha)\). For the Gaussian, convexity and
\eqref{eq:normal} give \(H(s)\le H(1)s\le 2s\) on \([0,1]\), so
\(r\ge1/4\) and therefore \(P\le1+r^2+\log2\le36r^2\), which gives
\(\lambda\ge\sqrt P/(48\alpha)\). Writing \(\Phi\) for the standard
normal distribution function, the same estimates at the absolute
Gaussian quantile \(q_c=\Phi^{-1}((1+c)/2)\) yield
\(\sqrt P/6\le q_c\le\sqrt{2P}\) for \(c\ge1/2\), confirming that
the Gaussian dilation \(\Theta(\sqrt P/\alpha)\) matches the
one-dimensional radius ratio \(q_c/\alpha\).

\section{Quadratic subset constraints}\label{sec:quadratic}
Hua, Song and Tudose \cite[Theorem~A.3]{HST26} obtain quadratic
subset constraints with three summands as a modified version of
Talagrand's Problem~3.2. To invoke their norm comparison for two
solid inputs, I construct a compact solid convex body whose gauge
has bounded Gaussian expectation.

\begin{corollary}[Two-sum quadratic constraints]\label{cor:quad}
There is a universal \(L\ge1\) such that for every pair of Borel
solid sets \(A,B\subseteq\R^n\) of Gaussian mass at least \(1/2\)
there is a finite sequence of nonempty subsets \(I_k\subseteq[n]\)
with \(L|I_k|\ge\log(k+1)\), \(k\ge1\), and
\[
       \sum_{i\in I_k}x_i^2\le |I_k|/L\text{ for all }k
       \quad\Longrightarrow\quad x\in A+B.
\]
\end{corollary}
\begin{proof}
First note that the Gaussian odds \(g(s)=e^{H(s)}-1\) satisfy
\begin{equation}\label{eq:gaussodds}
 g(s)\le \tfrac12 e^{6s^2}\qquad (s\ge0).
\end{equation}
For \(s\le1\), the bound \(H(s)\le2s\) from Section~4.3 gives
\(g(s)\le e^{2s}-1\le e^{4s}/4\) (since \((e^{2s}-2)^2\ge0\)), and
\(4s\le6s^2+\log2\) yields \(e^{4s}/4\le\frac12 e^{6s^2}\); for
\(s\ge1\), \eqref{eq:normal} gives
\(g(s)<e^{H(s)}\le 2e^{s^2}\le\frac12 e^{6s^2}\) since
\(e^{5s^2}\ge e^5>4\).

Take the weights \(w_I\) of \eqref{eq:mixed} at \(\alpha=1/2\) and
add \(1\) to the weight of \([n]\), putting
\(\tilde w_I=w_I+\one_{\{I=[n]\}}\). The added full-set term keeps
the sublevel bounded:
\[
 T(x)=\sum_I \tilde w_I 2^{-|I|}\exp\left(\tfrac38\sum_{i\in I}x_i^2\right),
 \qquad K=\{x:T(x)\le4\}.
\]
Since \(T\) is convex with \(T(0)\le\sum_I\tilde w_I\le2\), \(K\) is
a compact solid convex neighbourhood of zero. For a standard
Gaussian \(G\), \(\E e^{3G_1^2/8}=2\) gives
\(\E T(G)=\sum_I\tilde w_I\le2\). Writing \(t=1+T(x)\ge1\),
convexity of \(T\) along the segment from \(0\) to \(x\) yields
\[
 T(x/t)\le \frac{1}{t}T(x)+\left(1-\frac{1}{t}\right)T(0)
       \le \frac{T(x)+2T(x)}{1+T(x)}\le3<4.
\]
Hence \(x/(1+T(x))\in K\), so the gauge of \(K\) satisfies
\(\norm{x}_K\le 1+T(x)\) and therefore
\(S_K=\E\norm{G}_K\le 1+\E T(G)\le3\). Now suppose \(64x\in K\).
By convexity of \(g\) with \(g(0)=0\) and \eqref{eq:gaussodds},
\[
 g(|x_i|)\le \tfrac{1}{16}g(16|x_i|)
         \le \tfrac{1}{32}\exp\big(6(16x_i)^2\big)
         = \tfrac{1}{32}\exp\big(\tfrac38(64x_i)^2\big),
\]
using \(6\cdot 16^2=\frac38\cdot 64^2\). For every nonempty \(I\),
\(32^{-|I|}\le\frac{1}{16}2^{-|I|}\), and since \(w_\varnothing=0\)
and \(w_I\le\tilde w_I\), the sum in \eqref{eq:mixed} is at most
\(T(64x)/16\le 4/16<1/2\), which forces \(x\in A+B\).

Because \(K\) is solid, the coordinate basis is \(1\)-unconditional
for \(\norm{\cdot}_K\). By \cite[Proposition~A.4]{HST26}, citing
\cite[Theorem~19.2.15 and Exercise~19.2.16]{Tal21}, there exist a
universal constant \(C\ge1\) and a finite sequence of nonempty
subsets with \(|I_k|\ge\log(k+1)\) such that
\[
 \norm{x}_K\le C S_K\sup_k
       \left(\frac{\sum_{i\in I_k}x_i^2}{|I_k|}\right)^{1/2}.
\]
Take \(L=(256C)^2\ge1\), so in particular \(L|I_k|\ge|I_k|\ge\log(k+1)\),
matching the form of \cite[Theorem~A.3]{HST26}. The quadratic
constraints then imply \(\norm{64x}_K\le192C/\sqrt L=3/4<1\), hence
\(64x\in K\) and \(x\in A+B\).
\end{proof}

\section{Continuous stochastic domination of thinned
subgaussian magnitudes}\label{sec:thinning}
Recall that a random vector \(U\) is stochastically dominated by
\(V\) coordinatewise if \(\PP(U\in E)\le\PP(V\in E)\) for every
Borel upward set \(E\subseteq\R^n\); by Strassen's theorem
\cite{Strassen65}, this is equivalent to a coupling with \(U\le V\)
coordinatewise. For an upward event, the signed lift equals one on
success, so its uncentered second moment directly gives a stochastic
comparison.

\begin{proposition}[General product moment criterion]\label{prop:dom}
Let \(R\ge0\) be a random vector, and \(M\) an independent
product Bernoulli\((t)\) mask, \(0<t<1\). Let \(W\) be a nonnegative
product target with \(p_i(R_i)>0\) almost surely. If for every
\(I\subseteq[n]\)
\[
   \E_R\prod_{i\in I}g_i(R_i)
                      \le ((1-t)/t)^{|I|},
\]
then \(M\odot R\) is stochastically dominated by \(W\)
coordinatewise.
\end{proposition}
\begin{proof}
Let \(f\) be the indicator of an arbitrary Borel upward set.
Whenever \(f(m\odot r)=1\), all nonzero kernel weights in
\eqref{eq:lift} occur at \(w\ge m\odot r\) and therefore satisfy
\(f(w)=1\); normalization of the signed kernel then gives
\(L_r f(m)=1\), so \(f(m\odot r)\le |L_r f(m)|^2\) everywhere.
Applying the uncentered part of Lemma~\ref{lem:kernel}, averaging
over \(R\), and using the moment assumption yields
\[
 \PP(M\odot R\in\{f=1\})
 \le \sum_I \norm{f_I}_{L^2(\nu)}^2
 =\E_W f^2=\PP(W\in\{f=1\}). \qedhere
\]
\end{proof}

\begin{theorem}[Continuous subgaussian thinning]\label{thm:subg}
Let \(X\) be any random vector in \(\R^n\) with
\[
 \E e^{\ip{u}{X}}\le e^{\sigma^2\norm{u}^2/2}
             \quad\text{for all }u\in\R^n,\qquad 0<\sigma\le1/4.
\]
Let \(M\) be an independent fair coordinate mask. Then
\(M\odot\abs X\) is stochastically dominated by independent
standard Gaussian magnitudes.
\end{theorem}
\begin{proof}
I use an auxiliary standard Gaussian vector \(Y\), independent
of \(X\), to linearize the quadratic exponential. For every subset
\(I\subseteq[n]\), the Gaussian moment generating function,
Tonelli's theorem, and the subgaussian bound give
\begin{align*}
 \E_X \exp\left(6\sum_{i\in I}X_i^2\right)
 &=\E_Y\E_X\exp\left(2\sqrt3\sum_{i\in I}Y_iX_i\right)\\
 &\le \E_Y\exp\left(6\sigma^2\sum_{i\in I}Y_i^2\right)
 \le 2^{|I|},
\end{align*}
since \(6\sigma^2\le3/8\) and \(\E e^{3Y_i^2/8}=2\). Combining this
with the Gaussian odds estimate \(g(s)\le e^{6s^2}/2\) from
\eqref{eq:gaussodds} yields \(\E\prod_{i\in I}g(|X_i|)\le1\), and
Proposition~\ref{prop:dom} at \(t=1/2\) concludes the proof.
\end{proof}

Because the complementary mask satisfies the same domination,
Strassen's coupling theorem \cite{Strassen65} allows one to couple
each of the two masked magnitude vectors with a product standard
Gaussian magnitude vector that dominates it coordinatewise.
Conditionally on \((X,M)\), sampling the two coupling kernels
independently at \(M\odot\abs X\) and \((1-M)\odot\abs X\) preserves
both product marginals and produces two Gaussian magnitude vectors
whose sum dominates \(\abs X\) coordinatewise (without requiring the
two targets to be mutually independent, and without giving an exact
two-Gaussian representation).

For Borel solid sets \(A,B\subseteq\R^n\) with
\(\gamma_n(A)+\gamma_n(B)>1\), solidity and the union bound
immediately give
\[
 \PP\big(M\odot X\in A,\ (1-M)\odot X\in B\big)
                         \ge \gamma_n(A)+\gamma_n(B)-1>0.
\]
In particular, \(\PP(X\in A+B)\ge\gamma_n(A)+\gamma_n(B)-1>0\),
whereas the direct convexification construction in Sections~3--4
handles input masses summing to at most one.

\begin{remark}[Sharpness and limitations]
The constant \(3\) in Theorem~\ref{thm:gaussian} comes from using
the uniform factor \((7\rho/9)^d<\rho/2\) across all odd degrees
\(d\ge3\) and need not be optimal; I do not know whether
\(A+A\) itself, or \((1+\varepsilon)(A+A)\), already contains a
solid convex body of Gaussian measure \(1/2\), nor what the largest
valid subgaussian parameter \(\sigma\) is in
Theorem~\ref{thm:subg}. Two structural hypotheses are essential to
the method here: coordinatewise solidity makes the signed lift
vanish whenever a masked piece misses \(A^+\), and log-concavity of
the magnitude survival functions is what pulls convex sublevels in
hazard coordinates back to convex sets in \(\R^n\). Removing either
assumption requires a different mechanism.
\end{remark}

\section{Scope of the verification}
\input{lean-scope.tex}

\section*{Use of AI tools}
I used GPT 6.3 Astra (OpenAI, Codex) to review the literature,
develop the signed kernel argument and refine the dilation bounds.
I also used it to draft and revise the manuscript and to formalize
the results in Lean, with the norm comparison in Section~5 as an input.
Gemini 4 Neon reviewed the manuscript and edited the exposition.

\end{document}

%% file: lean-scope.tex
The following declarations are in the \texttt{SolidSum} namespace.
Both main theorems include compactness, convexity, solidity,
nonempty interior, the mass bound and containment.
\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\hline
Result & Lean declaration or declarations\\
\hline
Theorems 1.1 and 1.2 & \texttt{gaussian\_two\_sum}, \texttt{product\_two\_sum}\\
Lemma 2.1 & \texttt{kernel\_energy}\\
Corollary 3.2 & \texttt{two\_inputs}\\
Theorem 4.1 & \texttt{gaussian\_order\_upper}, \texttt{gaussian\_order\_lower}\\
Theorem 4.2 & \texttt{product\_order\_upper}, \texttt{product\_order\_lower}\\
Corollary 5.1 & \texttt{bounded\_mean\_body}, \texttt{quadratic\_constraints}\\
Proposition 6.1 & \texttt{domination}\\
Theorem 6.2 & \texttt{subgaussian\_thinning}\\
\hline
\end{tabular}
\end{center}
Only \texttt{quadratic\_constraints} requires an external theorem as
a hypothesis. The predicate \texttt{NormComparison} states
\cite[Proposition~A.4]{HST26} for gauges of compact solid convex
neighbourhoods of zero. Lean proves the mean bound and the reduction
to that comparison. Section~6 is formalized as inequalities for all
Borel upward sets. The coupling via Strassen's theorem is on paper.
Lean checks the joint event bound directly by the union bound
(\texttt{joint\_mask\_bound}) and the quantile comparison in Section~4
(\texttt{normal\_quantile}).

\paragraph{A shorter route to the energy bound.}
For the indicator \(f=\one_{A^+}\) with \(\E f(W)^2=\alpha\), the
formal proof uses a version of Bessel's inequality that avoids the
full product-ANOVA decomposition. For each \(I\subseteq[n]\), choose
a threshold vector \(r^I\) with positive survival probabilities,
independently of the choices for other sets, and write
\[
 T_I=\prod_{i\in I} k_{i,r_i^I}(W_i),\qquad
 \tilde d_I=\E[f(W)T_I],\qquad v_I=\E T_I^2.
\]
For \(I\ne J\), a coordinate in the symmetric difference contributes
a centered factor to \(\E[T_I T_J]\), so the \(T_I\) remain
orthogonal even with distinct thresholds. Expanding
\(\E[(f(W)-\sum_I t_I T_I)^2]\ge0\) therefore gives
\[
 \sum_I (2t_I\tilde d_I-t_I^2 v_I)\le\alpha .
\]
Taking the supremum in each summand separately over \(t_I\in\R\) and
\(r^I\) yields a sum of suprema bounded by \(\alpha\), because the
choices decouple and the sum is finite. The empty set contributes
\(\alpha^2\). For each nonempty \(I\), the supremum \(\hat b_I\) is
nonnegative and satisfies \(\tilde d_I^2\le \hat b_I v_I\) for every
threshold vector: when \(v_I=0\), the upper bound on
\(2t_I\tilde d_I\) for all \(t_I\in\R\) forces \(\tilde d_I=0\).
Thus \(\sum_{I\ne\varnothing}\hat b_I\le\alpha(1-\alpha)\) suffices
in place of \eqref{eq:varmass} throughout the proof of
\eqref{eq:psiMean}.

\paragraph{Replay.}
With Lean~4.36.0 the script \texttt{lean/check.sh} recompiles
15 modules and checks 230 axiom reports against
\emph{propext}, \emph{Classical.choice} and \emph{Quot.sound}.